\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,amsmath,amsthm,amsfonts,bbm,mathtools}
\usepackage{microtype,xcolor,tikz-cd}
\microtypesetup{expansion=false}
\usepackage[letterpaper,textwidth=16.4cm,textheight=24cm,hmarginratio=1:1,headheight=14pt]{geometry}
\usepackage{hyperref}
\definecolor{medium-blue}{rgb}{0,0,.8}
\hypersetup{colorlinks,linkcolor=purple,citecolor=medium-blue,urlcolor=medium-blue,
  pdftitle={Pivotal and spherical structures on fusion 2-categories},pdfauthor={Quan Chen}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{{\small DOI:#1}}}

\def\semicolon{;}
\def\applytolist#1{%
    \expandafter\def\csname multi#1\endcsname##1{%
        \def\multiack{##1}\ifx\multiack\semicolon
            \def\next{\relax}%
        \else
            \csname #1\endcsname{##1}%
            \def\next{\csname multi#1\endcsname}%
        \fi
        \next}%
    \csname multi#1\endcsname}
\def\calc#1{\expandafter\def\csname c#1\endcsname{{\mathcal #1}}}
\applytolist{calc}ABCDEFGHIJKLMNOPQRSTUVWXYZ;
\def\bbc#1{\expandafter\def\csname bb#1\endcsname{{\mathbb #1}}}
\applytolist{bbc}ABCDEFGHIJKLMNOPQRSTUVWXYZ;
\def\bfc#1{\expandafter\def\csname bf#1\endcsname{{\mathbf #1}}}
\applytolist{bfc}ABCDEFGHIJKLMNOPQRSTUVWXYZ;
\def\sfc#1{\expandafter\def\csname s#1\endcsname{{\sf #1}}}
\applytolist{sfc}ABCDEFGHIJKLMNOPQRSTUVWXYZ;
\def\fc#1{\expandafter\def\csname f#1\endcsname{{\mathfrak #1}}}
\applytolist{fc}ABCDEFGHIJKLMNOPQRSTUVWXYZ;

\theoremstyle{definition}
\newtheorem{thm}{Theorem}[section]
\newtheorem{thmalpha}{Theorem}

\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\id}{\operatorname{id}}
\DeclareMathSymbol{\square}{\mathbin}{AMSa}{"03}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Bim}{\mathsf{Bim}}
\newcommand{\Mod}{\mathsf{Mod}}
\newcommand{\Vect}{{\mathsf{Vect}}}
\newcommand{\mop}{\operatorname{mop}}
\newcommand{\one}{\mathbbm{1}}

\begin{document}
\title{Pivotal and spherical structures on fusion 2-categories}
\author{Quan Chen}
\date{}
\begin{abstract}
Inspired by \cite{hexagon:2612.01691v2}, we prove that every pivotal prefusion $2$-category is spherical in the sense of Douglas and Reutter \cite{1812.11933}.
We also show that a pivotal structure on the fusion $2$-category of $\cC$-$\cC$ bimodule categories forces the fusion $1$-category $\cC$ to admit a spherical structure.
\end{abstract}
\maketitle

\section{Introduction}

Does every fusion $2$-category admit a pivotal structure?
Is every pivotal fusion $2$-category spherical?
In the setting of Douglas and Reutter \cite[Defs.~2.2.4 and 2.3.2]{1812.11933}, a planar pivotal structure gives compatible two-sided adjoints for $1$-morphisms.
A pivotal structure also supplies duals for objects, allowing us to close a planar trace around the front or the back of a sphere.
Sphericality requires the two closures to give the same scalar.

In the \href{https://ora.ox.ac.uk/objects/uuid\%3A0a69310b-9c1b-4e6a-95bc-7bf5fe478035/files/spv63g196k\#page=60}{accepted version} of \cite{1812.11933}, just after Definition~2.3.2, Douglas and Reutter noted that they knew of no pivotal prefusion $2$-category that failed to be spherical.
Their related work on pivotal structures on monoidal $2$-categories is in preparation \cite{DouglasReutterPivotal}.

My interest in the second question arose in joint work with Ferrer, Hungar, Penneys and Sanford on manifestly unitary higher Hilbert spaces.
There we interpreted the standardness axiom $(\mathrm{H}^*3)$ as a sphericality condition for the duality maps of an algebra object.
David Reutter suggested that its nonunitary analogue might be automatic \cite[Def.~6.9 and Rem.~6.10]{doi:10.1112/jlms.70532}.
Here we ask the analogous question for the duality maps supplied by a pivotal structure.

The first question has a negative answer even for connected fusion $2$-categories.
For a fusion category $\cC$ over $\bbC$, let $\Bim(\cC)$ denote the $2$-category of finite semisimple $\cC$-$\cC$ bimodule categories with tensor product $\boxtimes_{\cC}$.

\begin{thmalpha}\label{thm:obstruction}
If $\Bim(\cC)$ admits a planar pivotal structure, then $\cC$ admits a pivotal structure.
If $\Bim(\cC)$ admits a pivotal structure, then $\cC$ admits a spherical structure.
In particular, there exists a connected fusion $2$-category over $\bbC$ with no planar pivotal structure.
\end{thmalpha}

Both implications come from the free bimodule category $\cC\boxtimes\cC$.
As we show in \S\ref{sec:obstruction}, this object is simple and its endomorphism category contains $\cC$ as a full tensor subcategory.
The last assertion follows by applying the first implication to the example in \cite[Thm.~2.1]{hexagon:2612.01691v2}.

Our answer to the second question is independent of this example.

\begin{thmalpha}\label{thm:spherical}
Every pivotal prefusion $2$-category $\cX$ over an algebraically closed field $k$ of characteristic zero is spherical.

In particular, for every $u\in\cX(X\to Y)$ and $\alpha\in\cX(u\Rightarrow u)$,
the back trace $\Tr_{\mathrm B}(\alpha)$ and the front trace $\Tr_{\mathrm F}(\alpha)$ defined in \eqref{eq:circles} are equal in $k$.
\end{thmalpha}

For a simple object $X$, let $r_X$ be the ratio of the back and front evaluations of the $X$-labelled sphere.
In \S\ref{sec:spherical} we use the cusp for $X$ to express $r_X$ as a quotient of two totally positive algebraic numbers.
For simple $X,Y$, closing the two ends of $X\square Y$ in either order gives $r_Z=r_Xr_Y$ for each simple summand $Z$.
The ratios thus form a finite multiplicatively closed set, so each is a root of unity.
Total positivity forces $r_X=1$.

\medskip
\noindent\textbf{AI statement.}
GPT-6.3 Astra was used to develop the proofs and prepare the manuscript.
The author takes full responsibility for the content of this paper.

\section{Planar traces and the two sphere evaluations}\label{sec:traces}

Let $\cX$ be a pivotal prefusion $2$-category over an algebraically closed field $k$ of characteristic zero.
We use the conventions and numbering of the \href{https://arxiv.org/abs/1812.11933v1}{2018 version} of \cite{1812.11933}.

\smallskip
\noindent\textbf{Objects, morphisms and composition.}
For objects $X,Y$, write $\cX(X\to Y)$ for the category of $1$-morphisms from $X$ to $Y$.
For parallel $1$-morphisms $u,u'$, write $\cX(u\Rightarrow u')$ for the vector space of $2$-morphisms from $u$ to $u'$.
We write $0$-, $1$- and $2$-composition in functorial order \cite[p.~11 and Def.~2.1.1]{1812.11933}.
$$
\begin{array}{@{}l@{\quad}l@{\qquad}l@{}}
 \text{Objects} & X,Y\in\cX & X\square Y\in\cX\\
 \text{$1$-morphisms} & u\in\cX(X\to Y),\quad v\in\cX(Y\to Z) &
 v\circ u\in\cX(X\to Z)\\
 \text{$2$-morphisms} & \alpha\in\cX(u\Rightarrow u'),\quad\beta\in\cX(u'\Rightarrow u'') &
 \beta\cdot\alpha\in\cX(u\Rightarrow u'')
\end{array}
$$
The tensor unit is $I$.
Write $\one_X$ for the identity $1$-morphism of $X$ and $\id_u$ for the identity $2$-morphism of $u$.
We abbreviate horizontal whiskering $\id_v\circ\alpha$ by $v\circ\alpha$, and similarly on the right.
For an object $A$, the operations $A\square-$ and $-\square A$ are strict $2$-functors.
For $f\in\cX(A\to B)$ and $g\in\cX(C\to D)$ the Gray interchanger identifies
$$
 (f\square D)\circ(A\square g)\cong(B\square g)\circ(f\square C).
$$

The hom categories are finite semisimple.
Every object is a finite direct sum of simple objects, and there are finitely many equivalence classes of simple objects.
An object $X$ is simple precisely when $\one_X$ is simple, and $I$ is simple
\cite[Defs.~1.2.7--1.2.8, Prop.~1.2.14 and Def.~2.1.6]{1812.11933}.
Set $E_X:=\cX(\one_X\Rightarrow\one_X)$.
For simple $X$ we identify $E_X$ with $k$ via $\lambda\mapsto\lambda\id_{\one_X}$.
We do not assume that separable monads split.

\smallskip
\noindent\textbf{Adjoints and planar traces.}
For $u\in\cX(X\to Y)$ we have $u\dashv u^*\dashv u$.
The unit and counit of $u\dashv u^*$ are
$$
 \eta_u\in\cX(\one_X\Rightarrow u^*\circ u),\qquad
 \epsilon_u\in\cX(u\circ u^*\Rightarrow\one_Y).
$$
For $\alpha\in\cX(u\Rightarrow u)$ the left and right planar traces are
$$
\begin{aligned}
 \tr_L(\alpha)&=\epsilon_{u^*}\cdot(u^*\circ\alpha)\cdot\eta_u\in E_X,\\
 \tr_R(\alpha)&=\epsilon_u\cdot(\alpha\circ u^*)\cdot\eta_{u^*}\in E_Y.
\end{aligned}
$$
Put $L(u)=\tr_L(\id_u)$ and $R(u)=\tr_R(\id_u)$.
Both traces are cyclic and commute with tensoring on either side by an object \cite[Defs.~2.2.1--2.2.3]{1812.11933}.
For $v\in\cX(Y\to Z)$ and $\beta\in\cX(v\Rightarrow v)$, substituting the unit and counit of the composite adjunction gives
$$
 \tr_R(v\circ\alpha)=\tr_R\big(v\circ\tr_R(\alpha)\big),\qquad
 \tr_L(\beta\circ u)=\tr_L\big(\tr_L(\beta)\circ u\big).
$$

\noindent\textbf{Back and front traces.}
The dual $X^\#$ has folds
$$
 e_X\in\cX(X\square X^\#\to I),\qquad i_X\in\cX(I\to X^\#\square X),
 \qquad e_X^*=i_{X^\#},\qquad X^{\#\#}=X.
$$
For $z\in E_X$ define the back and front evaluations in $E_I=k$ by
$$
 B_X(z)=\tr_R\big(e_X\circ(z\square X^\#)\big),\qquad
 F_X(z)=\tr_R\big(e_{X^\#}\circ(X^\#\square z)\big).
$$
For $\alpha\in\cX(u\Rightarrow u)$ the back and front $2$-spherical traces are respectively
\begin{equation}\label{eq:circles}
\begin{aligned}
 \Tr_{\mathrm B}(\alpha)&:=\tr_R\big(e_Y\circ(\alpha\square Y^\#)\big)
 =B_Y(\tr_R(\alpha))=B_X(\tr_L(\alpha)),\\
 \Tr_{\mathrm F}(\alpha)&:=\tr_R\big(e_{Y^\#}\circ(Y^\#\square\alpha)\big)
 =F_Y(\tr_R(\alpha))=F_X(\tr_L(\alpha)).
\end{aligned}
\end{equation}
Nesting gives the expressions at $Y$.
Applying the circular trace identity \cite[Prop.~2.2.9]{1812.11933} to $\alpha$ and then to $\tr_L(\alpha)$ gives
$$
 \Tr_{\mathrm B}(\alpha)
 =\tr_L\big((\alpha\square X^\#)\circ i_{X^\#}\big)
 =\tr_L\big((\tr_L(\alpha)\square X^\#)\circ i_{X^\#}\big)
 =B_X(\tr_L(\alpha)).
$$
The same argument with $(X^\#\square\alpha)\circ i_X$ gives the front identity \cite[Defs.~2.2.10 and 2.3.1]{1812.11933}.
Pivotality gives each row of \eqref{eq:circles} separately.
Sphericality asks that $B_X=F_X$ for every $X$ \cite[Def.~2.3.2]{1812.11933}.

\begin{lem}\label{lem:simple}
For $X$ simple, the scalars $b_X:=B_X(\id_{\one_X})=R(e_X)$ and $f_X:=F_X(\id_{\one_X})=R(e_{X^\#})$ are nonzero.
The induced pivotal structure on $\cX(X\to X)$ is spherical.
\end{lem}
\begin{proof}
For a simple $1$-morphism $u$ with simple target $Y$, adjunction gives multiplicity one for $\one_Y$ in $u\circ u^*$.
The unit $\eta_{u^*}$ and counit $\epsilon_u$ are nonzero, so their composite $R(u)$ is nonzero by semisimplicity.
Likewise $L(u)\ne0$ for simple source \cite[Lem.~2.3.10]{1812.11933}.
The equivalence
$$
 \cX(X\to X)\longrightarrow\cX(X\square X^\#\to I),
 \qquad v\longmapsto e_X\circ(v\square X^\#)
$$
has inverse $h\mapsto(h\square X)\circ(X\square i_X)$ up to the cusps.
It sends $\one_X$ to $e_X$, so $e_X$ is simple.
The duality equivalence between the endomorphism categories of $X$ and $X^\#$ takes identities to identities, so $X^\#$ and hence $e_{X^\#}$ are simple as well.
This proves both nonvanishing assertions.
For $u\in\cX(X\to X)$ and $\alpha\in\cX(u\Rightarrow u)$ the first row of \eqref{eq:circles} now gives $b_X\tr_R(\alpha)=b_X\tr_L(\alpha)$, and we can cancel $b_X$.
\end{proof}

\section{The free bimodule category}\label{sec:obstruction}

For a complex fusion category $(\cC,\otimes,\one)$, $\Bim(\cC)$ is a connected fusion $2$-category with $\square=\boxtimes_{\cC}$ \cite[Cor.~5.3.5 and Ex.~5.3.7]{doi:10.21136/hs.2023.07}.
Its $1$- and $2$-morphisms are bimodule functors and bimodule natural transformations.
The regular bimodule has endomorphism category $\cZ(\cC)$.
To recover $\cC$ we use the free bimodule.

\begin{proof}[Proof of Theorem~\ref{thm:obstruction}]
Equip the Deligne product $\cM=\cC\boxtimes\cC$ with the outer actions
$$
 a\triangleright(x\boxtimes y)\triangleleft b=(a\otimes x)\boxtimes(y\otimes b).
$$
Evaluation at $\one\boxtimes\one$ identifies the bimodule endofunctors of $\cM$ with $\cC\boxtimes\cC$ as a linear category.
Indeed, the module constraints identify $F(x\boxtimes y)$ with $x\triangleright F(\one\boxtimes\one)\triangleleft y$ and extend any map of the values at $\one\boxtimes\one$ uniquely to a bimodule natural transformation.
For the value $u\boxtimes v$ the corresponding functor is
$$
 F_{u,v}(x\boxtimes y)=(x\otimes u)\boxtimes(v\otimes y).
$$
Since $F_{u,v}\circ F_{u',v'}\cong F_{u'\otimes u,\,v\otimes v'}$, additive extension gives a tensor equivalence
$$
 \Bim(\cC)(\cM\to\cM)\simeq\cC^{\mop}\boxtimes\cC,
$$
where $\mop$ reverses the tensor product.
The tensor constraints are the associators in the two factors, so coherence follows from the pentagon.

The identity functor corresponds to $\one\boxtimes\one$, so $\cM$ is simple.
A planar pivotal structure induces a pivotal structure on $\Bim(\cC)(\cM\to\cM)$ under composition.
For a pivotal $2$-category this structure is spherical by Lemma~\ref{lem:simple}.
Both properties pass to $\cC$ along the fully faithful tensor functor $v\mapsto F_{\one,v}$.
Indeed, after identifying double duals by the canonical duality comparisons, full faithfulness lifts the pivotal isomorphisms and their monoidality equations.
The functor then preserves both traces and is faithful on scalars.

Choosing $\cC$ with no pivotal structure as in \cite[Thm.~2.1]{hexagon:2612.01691v2} rules out planar pivotality of $\Bim(\cC)$.
Taking $\cC$ pivotal with no spherical structure as in \cite[Cor.~3.2]{hexagon:2612.01691v2} rules out pivotality of $\Bim(\cC)$.
\end{proof}

\begin{cor}\label{cor:completion}
There is a spherical prefusion $2$-category whose semisimple completion admits no planar pivotal structure.
The completion can be chosen Morita equivalent to $2\Vect$.
\end{cor}
\begin{proof}
By \cite[Thm.~2.1]{hexagon:2612.01691v2} we may choose $\cC$ without a pivotal structure such that its braided center $\cZ(\cC)$ admits a spherical pivotal structure.
Thus $\cZ(\cC)$ is ribbon.
Its delooping $B\cZ(\cC)$ is spherical and its completion is $\Mod(\cZ(\cC))$
\cite[Const.~2.1.19, Rem.~2.2.8 and Ex.~2.3.5]{1812.11933}.
As linear $2$-categories, $\Mod(\cZ(\cC))$ and $\Bim(\cC)$ are equivalent \cite[Ex.~5.3.7]{doi:10.21136/hs.2023.07}.
This suffices to transport the obstruction at $\cM$, since a linear $2$-equivalence preserves endomorphism tensor categories.
Finally $\cZ(\cC)$ is nondegenerate and Witt equivalent to $\Vect$, so \cite[Ex.~5.4.6]{doi:10.21136/hs.2023.07} gives the Morita equivalence.
\end{proof}

In Remarks~2.3.7--2.3.8 of the \href{https://ora.ox.ac.uk/objects/uuid\%3A0a69310b-9c1b-4e6a-95bc-7bf5fe478035/files/spv63g196k\#page=61}{accepted version} of \cite{1812.11933}, Douglas and Reutter announce results on weak pivotal structures on completions and their strictification \cite{DouglasReutterPivotal}.
Corollary~\ref{cor:completion} rules out every planar pivotal structure in the sense of \cite[Def.~2.2.1]{1812.11933} on the indicated completion.

\section{Automatic sphericality}\label{sec:spherical}

For a simple object $X$ of $\cX$, set $r_X:=b_X/f_X$, where $b_X$ and $f_X$ are the nonzero sphere evaluations defined in Lemma~\ref{lem:simple}.
Although the sphere values can change under equivalence \cite[Warning~2.2.5]{1812.11933}, their ratio is constant on each connected component.
Indeed, for a simple $u\in\cX(X\to Y)$ between simple objects, \eqref{eq:circles} gives
$b_XL(u)=b_YR(u)$ and $f_XL(u)=f_YR(u)$.
Both planar traces are nonzero, so $r_X=r_Y$.

\subsection{Positivity}

Let $d$ be the spherical dimension on $(\cX(I\to I),\circ)$ from Lemma~\ref{lem:simple}.
For simple $X$, the object $X\square X^\#$ may be decomposable, so $L(e_X)$ need not be a scalar.
Simplicity of $e_X$ nevertheless gives a scalar $a_X\in k$ with
$$
 e_X\circ L(e_X)=a_X\id_{e_X}.
$$

\begin{lem}\label{lem:fold}
For every simple $X$ we have $a_X=a_{X^\#}\ne0$.
\end{lem}
\begin{proof}
Consider the two evaluations
$$
 p=e_X\square X,\qquad q=X\square e_{X^\#},
 \qquad p,q\in\cX(X\square X^\#\square X\to X).
$$
Tensor compatibility gives $p\circ L(p)=a_X\id_p$ and $q\circ L(q)=a_{X^\#}\id_q$.
The cusp gives $p\circ q^*\cong\one_X$ since $q^*=X\square i_X$.
By $q\dashv q^*$ and simplicity of $X$,
$$
 \cX(p\Rightarrow q)\cong\cX(p\circ q^*\Rightarrow\one_X)\cong k.
$$
Thus $p$ and $q$ have just one common simple summand $t$, with multiplicity one in both.

The endomorphism $p\circ L(q)$ factors through $p\circ q^*\circ q\cong q$.
It therefore vanishes on every summand of $p$ other than $t$.
On $t$ its restriction is $t\circ L(q)=a_{X^\#}\id_t$, by naturality of whiskering and the formula for $q\circ L(q)$.
Using $R(q^*)=L(q)$ and nesting, we obtain
$$
 1=R(p\circ q^*)=\tr_R\big(p\circ L(q)\big)=a_{X^\#}R(t).
$$
Taking adjoints gives $q\circ p^*\cong\one_X$.
Interchanging $p$ and $q$ now gives $1=a_XR(t)$.
\end{proof}

\begin{prop}\label{prop:positive}
For simple $X$, $d(e_X\circ e_X^*)$ is a totally positive algebraic number and
$$
 r_X=\frac{d(e_X\circ e_X^*)}{d(e_{X^\#}\circ e_{X^\#}^*)}.
$$
\end{prop}
\begin{proof}
By nesting, $d(e_X\circ e_X^*)=\tr_R(e_X\circ L(e_X))=a_Xb_X\ne0$.
Applying this to $X^\#$ as well and cancelling $a_X=a_{X^\#}$ by Lemma~\ref{lem:fold} gives the formula.

For positivity we adapt the \href{https://math.mit.edu/~etingof/EGNOcorr.pdf\#page=9}{corrected proof} of \cite[Thm.~7.21.12]{MR3242743}.
Let $N$ be the multiplicity matrix of
$$
 e_X\circ-\colon\cX(I\to X\square X^\#)\longrightarrow\cX(I\to I).
$$
For simple $v\in\cX(I\to X\square X^\#)$ and $i\in\cX(I\to I)$, adjunction gives
$$
 N_{i,v}=\dim_k\cX(e_X\circ v\Rightarrow i)=\dim_k\cX(v\Rightarrow e_X^*\circ i).
$$
Hence $e_X^*\circ-$ has matrix $N^{\mathsf T}$ and $NN^{\mathsf T}$ represents left multiplication by $[e_X\circ e_X^*]$.
Since $d$ is a unital ring homomorphism, $(d(i))_i$ is a nonzero left eigenvector with eigenvalue $d(e_X\circ e_X^*)$.
Every conjugate is a nonzero eigenvalue of the same positive semidefinite integral matrix, hence positive.
\end{proof}

\subsection{Closing the two ends of a tensor product}

We compare the evaluations on all of $E_{X\square Y}$ to detect individual summands.

\begin{lem}\label{lem:mixed}
For simple $X,Y$ and $z\in E_{X\square Y}$ we have $B_{X\square Y}(z)=r_Xr_Y F_{X\square Y}(z)$.
\end{lem}
\begin{proof}
Close the right and left ends of $z$ separately to obtain
$$
\begin{aligned}
 x&=\tr_R\big((X\square e_Y)\circ(z\square Y^\#)\big)\in E_X,\\
 y&=\tr_R\big((e_{X^\#}\square Y)\circ(X^\#\square z)\big)\in E_Y.
\end{aligned}
$$
By \cite[Def.~2.2.4, C2--C3]{1812.11933} we have
$e_{X\square Y}=e_X\circ(X\square e_Y\square X^\#)$ and $(X\square Y)^\#=Y^\#\square X^\#$.
Nesting the traces for this fold and its counterpart for $Y^\#\square X^\#$ gives
$$
 B_{X\square Y}(z)=B_X(x),\qquad F_{X\square Y}(z)=F_Y(y).
$$

For the mixed closure, insert $w=X^\#\square z\square Y^\#\in E_{X^\#\square X\square Y\square Y^\#}$ at the source of the square
$$
\begin{tikzcd}[column sep=5em,row sep=3.2em]
 X^\#\square X\square Y\square Y^\#
 \arrow[r,"X^\#\square X\square e_Y"]
 \arrow[d,"e_{X^\#}\square Y\square Y^\#"']
 \arrow[dr,phantom,"\cong" description]
 & X^\#\square X \arrow[d,"e_{X^\#}"]\\
 Y\square Y^\# \arrow[r,"e_Y"'] & I .
\end{tikzcd}
$$
Write $h$ for the path across then down and $g$ for the other path.
The interchange law for $2$-morphisms gives $\gamma\cdot(h\circ w)=(g\circ w)\cdot\gamma$ for the Gray interchanger $\gamma\in\cX(h\Rightarrow g)$.
Cyclicity and nesting give
$$
 F_X(x)=\tr_R(h\circ w)=\tr_R(g\circ w)=B_Y(y).
$$
Since $E_X=E_Y=k$, we have $B_X(x)=r_XF_X(x)$ and $B_Y(y)=r_YF_Y(y)$.
Combining these equalities gives $B_{X\square Y}(z)=r_Xr_YF_{X\square Y}(z)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spherical}]
Let $X,Y$ be simple and let $j\in\cX(Z\to X\square Y)$ be the inclusion of a simple summand.
The inclusion is simple \cite[Cor.~1.2.16]{1812.11933}, so $L(j)\ne0$.
Apply Lemma~\ref{lem:mixed} to $R(j)$ and use \eqref{eq:circles} to get
$$
 b_ZL(j)=B_{X\square Y}(R(j))
 =r_Xr_YF_{X\square Y}(R(j))=r_Xr_Yf_ZL(j).
$$
Thus $r_Z=r_Xr_Y$.
Such a summand always exists since the first partial closure in the proof of Lemma~\ref{lem:mixed} gives
$B_{X\square Y}(\id_{\one_{X\square Y}})=b_Xb_Y\ne0$.

By invariance under equivalence the ratios form a finite multiplicatively closed subset of $k^\times$.
Each ratio is thus a root of unity, and is totally positive by Proposition~\ref{prop:positive}.
Hence $b_X=f_X$ for every simple $X$.

Finally, write $A\simeq\bigoplus_s X_s$ with simple summands and inclusions $j_s\in\cX(X_s\to A)$.
By the universal property of the direct sum and simplicity of the $j_s$,
$$
 E_A\xrightarrow{\ \cong\ }\bigoplus_s\cX(j_s\Rightarrow j_s)\cong\bigoplus_s k,
 \qquad z\longmapsto(z\circ j_s)_s.
$$
For $s\ne t$, the composite $R(j_s)\circ j_t$ factors through $j_s\circ j_s^*\circ j_t\cong0$ since $j_s^*$ is a projection onto the $s$-th summand \cite[Prop.~1.1.3]{1812.11933}.
Thus only the $s$-th coordinate can be nonzero, even for repeated summands.
It is nonzero since \eqref{eq:circles} gives
$$
 B_A(R(j_s))=b_{X_s}L(j_s)=f_{X_s}L(j_s)=F_A(R(j_s))\ne0.
$$
Hence the $R(j_s)$ form a basis of $E_A$ on which $B_A$ and $F_A$ agree.
Equation~\eqref{eq:circles} now gives the asserted equality for all $\alpha$.
\end{proof}

\bibliographystyle{alpha}
\bibliography{bibliography}
\end{document}